%% file: main.tex
\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amssymb,mathtools,microtype}
\usepackage[colorlinks,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\cl}{\overline{\mathcal C}}
\title[The six-label threshold]{The six-label threshold for pair laws of nonnegative matchings circuits}
\author{Junho Yeo}
\address{Independent Researcher}
\urladdr{https://orcid.org/0009-0005-7827-6941}
\date{Preprint, version 1.0, December 31, 2026}
\hypersetup{pdftitle={The Six-Label Threshold for Pair Laws of Nonnegative Matchings Circuits},pdfauthor={Junho Yeo}}
\begin{document}
\begin{abstract}
We determine the smallest number of labels for which the quartet
inequalities fail to characterize approximation by nonnegative matchings
circuits on pair-supported signatures. The threshold is six.
Every pair law satisfying these inequalities with $k\leq 5$ active
parallel classes admits an exact bipartite realization of minimum
order $2k-2$. The five-class construction uses
a matching formed by the negative off-diagonal cofactors of the weight
matrix. On six labels, the complete split metric $CS(3,3)$, used by
Ercan to establish sharpness of a Ptolemaic negative-type inequality,
gives a counterexample. All fifteen singleton Rayleigh matrices are
positive definite and completely positive, yet the normalized pair law
has total variation distance greater than $10^{-9}$ from the closure of
circuit laws. Moving one port through the graph produces a martingale
of quartet slacks. Stopping at a rank threshold gives a necessary convex
hull condition for any number of labels. We also show that the pair law
of a complete split metric is approximable if and only if one part has
at most two points.
\end{abstract}
\maketitle
\section{The threshold}
Join a triangle to three independent vertices and assign each unordered
pair a probability proportional to its graph distance. The three pairs
of independent vertices have probability $1/9$ each. Each of the other
twelve pairs has probability $1/18$. Can a weighted matching on some
graph select exactly these pairs with these probabilities? Every
restriction to five labels, after normalization, admits such a graph.
On all six labels, even a sequence of graphs of increasing order cannot
approximate the law.

A matchings circuit is a finite undirected loopless graph with a dangling
edge (port) for each label in a fixed finite set $E$. Several ports may
meet a vertex. Edge and port weights and vertex fugacities are
nonnegative. The signature $f(S)$ sums, over matchings using exactly
the ports $S$, the product of selected weights and fugacities at
uncovered vertices. We impose neither planarity nor a bound on graph
order. Write $\mathcal C$ for the laws obtained by normalizing nonzero
signatures on all $2^E$ boundaries. For a probability law, membership
in $\cl$ is equivalent to being a coefficientwise limit of positive
multiples of signatures: simply renormalize. It is also equivalent to
zero infimal total variation distance from $\mathcal C$.

Our targets vanish outside pairs. Write $ij$ for $\{i,j\}$, and regard a
nonzero array of pair weights as a law after dividing by its sum over
unordered pairs. A quartet test asks that the three products on the
three partitions of four distinct labels into pairs satisfy all triangle
inequalities. Parallel classes are defined in Section~\ref{sec:five}.

\begin{theorem}\label{thm:main}
The least number of active classes of a pair law satisfying all quartet
tests but lying outside $\cl$ is six. The same minimum holds for failure
of exact realization, and for failure of either conclusion under the
additional assumption that every singleton Rayleigh matrix is completely
positive. The minimum number of labels is also six in all four cases.
\end{theorem}

Theorem~\ref{thm:five-classes} gives the construction below the threshold.
Theorem~\ref{thm:six} and Proposition~\ref{prop:cp} establish the
obstruction at six. The coincidence of the two thresholds leaves open
whether every approximable pair law admits an exact realization.

\subsection{The same six points in two problems}
The array in the opening paragraph is the complete split metric $CS(3,3)$.
Ercan uses exactly this metric in the proof of \cite[Theorem~9.1,
pp.~13--14]{ercan} to show that the universal negative-type exponent
for six-point Ptolemaic metrics is one. Indeed, if $W$ is the distance
matrix and $v=(1,1,1,-1,-1,-1)^{\mathsf T}/3$ with clique labels first,
then
\[
 v^{\mathsf T} W^{\circ p}v=\tfrac23(1+2^p)-2,
\]
where the power is entrywise and $p>0$. This vanishes at $p=1$ and is
positive for $p>1$. The more general equality cases for fixed sign
patterns are treated in \cite[Theorem~4.1 and Corollary~4.2]{twoset}.
The two-block examples of Baker, Huh, Kummer and Lorscheid
\cite[Proposition~6.1]{bhkl} also give this array up to positive diagonal
scaling: start with $\sqrt2$ within each triple and one across, and
scale the two triples by $2^{-1/4}$ and $2^{1/4}$.

We ask whether a single circuit can approximate the normalized distances
of this known metric. The distinction matters: on six labels the quartet
inequalities alone imply complete positivity of all fifteen singleton
Rayleigh matrices (Proposition~\ref{prop:automatic}). No test of these
fifteen matrices for complete positivity can therefore detect the
obstruction.

\subsection{From local tests to one circuit}
McQuillan proved windability for matchings circuits in the rational
model \cite[Lemma~28]{mcq}. Cai and Liu classified nonnegative
four-terminal signatures of fixed parity in their perfect matching
model \cite[Theorem~15]{cl}. On pair support the four-terminal test
reduces to the quartet inequalities. For this support,
\cite[Theorem~C]{two} gives the result through four classes, including
the order bound. We include the base cases to specify the construction.
The ten-label obstruction in \cite[Theorem~D]{one} violates a necessary
complete positivity test. Our six-label example answers negatively the
sufficiency question in \cite[Further questions]{two}.

To rule out all graph orders, we follow a single port. At each step
one of two conditional boundary laws changes while the other stays
fixed. Their bilinear statistics are martingales. The resulting convex
hull condition (Theorem~\ref{thm:hull}) turns selected tight quartets
into restrictions on an entire limiting distribution. It also yields
an exact test on a family specified by four equalities
(Theorem~\ref{cor:marks}). Theorem~\ref{thm:splits} settles all complete
splits. Theorem~\ref{thm:copies} gives strict counterexamples with
completely positive singleton matrices in every order from six on.
Appendix~\ref{sec:quant} gives a numerical separation and a
strict rational example. The numerical constant is not intended to be
sharp.

\input{five}
\input{six}
\input{splits}
\section{What the individual matrix tests miss}\label{sec:cp}
For distinct $i,j$ let the singleton Rayleigh matrix on the other labels be
\[
 R^{ij}_{rs}=\tfrac12(w_{ir}w_{js}+w_{is}w_{jr}-w_{ij}w_{rs}).
\]
For pair laws in $\cl$ each such matrix must be completely positive,
meaning that it has a Gram representation by nonnegative vectors
\cite[Proposition~13]{one}. We now see that these individual tests
cannot replace a joint realization.

\begin{proposition}\label{prop:automatic}
For positive pair weights on six labels satisfying the quartet tests,
every singleton Rayleigh matrix is completely positive.
\end{proposition}
\begin{proof}
Fix anchors $i,j$. Scale to $w_{ir}=1$ for $r\ne i$ as in
Section~\ref{sec:port}. This changes $R^{ij}$ by positive diagonal
congruence and an overall positive factor. The five remaining labels
carry a Ptolemaic metric $d$ and the scaled matrix is
\[
 R^{ij}_{rs}=(d_{jr}+d_{js}-d_{rs})/2.
\]
For any vector $u$ on the four nonanchor labels, extend it by
$u_j=-\sum_{r\ne i,j}u_r$. The quadratic form of this matrix on the
original vector is $-u^{\mathsf T}du/2$ on the extension. This is
nonnegative by the five-point negative-type bound
\cite[Theorem~6.2]{ercan}. The triangle inequalities give entrywise
nonnegativity. In order four these conditions imply complete positivity
by Maxfield and Minc \cite{mm}.
\end{proof}

For the obstruction we give the factors explicitly, without using the
preceding two external results.

\begin{proposition}\label{prop:cp}
Every $R^{ij}$ for the raw six-label example is positive definite and
completely positive.
\end{proposition}
\begin{proof}
Put $P=E\setminus B$. For anchors both in $P$, give the three remaining
$B$ labels the first three coordinate vectors of $\mathbb R^4$ and the
last $P$ label $(1,1,1,1)/2$. For anchors both in $B$, give the three
$P$ labels the first three coordinate vectors and the remaining $B$
label $(1,1,1,1)$. For mixed anchors, order the remaining labels with
$P$ first. The four rows of the following matrix are Gram vectors,
where $t=1/\sqrt 2$:
\[
 \begin{pmatrix}
 1/2&1/2&t&0\\ 1/2&1/2&0&t\\ 1&0&t&t\\ 0&1&t&t
 \end{pmatrix}.
\]
In each case the dot products give the displayed formula and the four
vectors are independent. For the mixed matrix, a vanishing combination
with coefficients $a,b,c,d$ forces $c=d=-(a+b)/2$ from the first two
coordinates and then $a=b=0$ from the last two.
\end{proof}

\subsection{Strict examples in every larger order}
\begin{theorem}\label{thm:copies}
For each $n\ge6$ there is a positive rational pair law on $n$ labels
outside $\cl$ for which all quartets are strict and every singleton
Rayleigh matrix is positive definite and completely positive.
\end{theorem}
\begin{proof}
Use the strict six-label law of Corollary~\ref{cor:quant-strict} before
normalization. Choose a clique label $o$, so $w_{oj}=1$ for the five
other labels $F$. Replace $o$ by $n-5$ copies, each retaining those
weights. Give every pair of distinct copies the same small positive
rational weight $h$. Restriction to one copy and $F$ rules out
approximation. Quartets with two copies have products $1,1,hw_{ij}$;
with three or more copies the products agree. Thus strictness persists.

Write $J$ for an all-ones matrix of the indicated size and $I$ for
an identity matrix. We check the three possible anchor types. All
references to a small $h$ can be met simultaneously, since only
finitely many anchor types and choices in $F$ occur.

\emph{No copy anchored.} Start with the old order-four matrix and
subtract $hw_{ij}/2$ from its $oo$ entry for anchors $i,j$. It remains
positive definite and entrywise positive, hence completely positive
\cite{mm}. Duplicate row and column $o$ for all copies, then restore
$hw_{ij}/2$ on each copy diagonal. This gives exactly the required
matrix. The diagonal correction is completely positive and removes
the nullspace introduced by duplication.

\emph{One copy anchored.} Let $j\in F$ be the other anchor, $u$ the
column $(w_{jr})_{r\in F\setminus\{j\}}$, and $R$ the old order-four
matrix for $o,j$. The new matrix, in the order remaining old labels
then remaining copies, is
\[
 \begin{pmatrix}R-\tfrac h2 uu^{\mathsf T}&0\\0&\tfrac h2 I\end{pmatrix}
 +\tfrac h2\binom{u}{\mathbf1}\binom{u}{\mathbf1}^{\mathsf T}.
\]
The first block remains positive definite and entrywise positive, so
both summands are completely positive and the sum is positive definite.

\emph{Two copies anchored.} Divide each remaining copy row and column
by $h$. With $W_F$ the old weight matrix on $F$, the result is
\[
 \tfrac12 J+\tfrac12\begin{pmatrix}J-hW_F&0\\0&I\end{pmatrix}.
\]
Here $-W_F$ is positive definite on $\mathbf1^\perp$. Indeed, for
$v$ of sum zero write $S=\sum_{b\in B}v_b$ and $t=2-10^{-9}$. Then
\[
 -v^{\mathsf T}W_Fv=\|v_{F\setminus B}\|^2+t\|v_B\|^2-(t-1)S^2
 \ge (3/2-2t/3)S^2.
\]
This is positive for $S\ne0$, and for $S=0$ use the equality directly
when $v\ne0$. In the orthogonal decomposition along $\mathbf1$
and its complement, $J-hW_F$ has lower block $hD$ with $D$ positive
definite, off-diagonal blocks of order $h$, and upper entry $5+O(h)$.
The Schur complement of $hD$ is $5+O(h)>0$. The positive definite
square root of $J-hW_F$ is therefore defined and converges to $J/\sqrt5$,
which is entrywise positive. The square root itself therefore gives
a nonnegative Gram factor for small $h$. This proves both assertions
also in the last case.
\end{proof}

\section{Open questions}
Which positive six-label arrays belong to $\cl$? In particular, for two
triples with constant weights within and across the parts,
Proposition~\ref{prop:blocks} gives exact realization for $\rho\leq3/2$.
Appendix~\ref{sec:quant} excludes ratios sufficiently close to two.
Which intermediate ratios are attainable?

Does the convex hull condition at every anchor characterize the patterns
of tight quartets that occur in $\cl$? The condition alone cannot decide
membership: if all quartets are strict, there are no tight triangles to
impose. More generally, can a pair law be approximated arbitrarily well
without admitting any finite realization?

\appendix
\section{A second construction on five labels}
\input{transfer}
\input{quant}

\section*{Verification}
The Lean 4 supplement (\texttt{Vamos.PaperIII}) formalizes all sixteen
numbered results and the alternative construction in Appendix~A. The
formal proof treats nonnegative monomer weights directly and uses a
potential on finite splitting trees for the limiting argument. The
supplement maps the statements to their Lean declarations and includes
instructions for kernel replay. Separate exact arithmetic checks cover
the five-label grid $\{1,2,3\}^{10}$, the six-label example, sample
extensions and the constants in Appendix~B. No proof depends on a
numerical search.

\section*{Use of AI tools}
OpenAI ChatGPT and Codex, including GPT-6.3 Astra agents, assisted with
developing mathematical arguments, searching the literature,
programming, formalizing and reviewing the proofs in Lean, and drafting
and revising the manuscript. The author directed the work and takes
responsibility for the manuscript.

\end{document}

%% file: five.tex
\section{Five classes: exact realization at minimum order}\label{sec:five}

Let $W=(w_{ij})_{i,j\in E}$ be symmetric, entrywise nonnegative,
nonzero and hollow, so $w_{ii}=0$.  The desired signature is $w_{ij}$
on $\{i,j\}$ and zero off pairs.  The quartet inequalities are
\begin{equation}\label{eq:five-quartet}
 Q(i,j;a,b):=w_{ia}w_{jb}+w_{ib}w_{ja}-w_{ij}w_{ab}\ge 0
 \qquad(i,j,a,b\text{ distinct}).
\end{equation}
Discard zero rows and take the connected components of the graph
joining distinct remaining labels of pair weight zero.  Call these the
active classes.

\begin{theorem}\label{thm:five-classes}
Suppose there are $k\le 5$ active classes.  The following are equivalent:
\begin{enumerate}
\item The quartet inequalities hold.
\item The desired signature belongs to the coefficientwise closure of
nonnegative multiples of matchings circuit signatures.
\item The desired signature has an exact bipartite realization with
zero fugacities on $2k-2$ vertices.
\end{enumerate}
When they hold, $2k-2$ is the minimum order even for general exact
realizations.  Rational input admits rational weights.
\end{theorem}

The key to the five-class case is to recover one row of the weight
array as a nonnegative combination of the other four, away from its
diagonal entry. The next lemma turns such a combination into a circuit.
For a set $T$ of $m\ge 3$ labels, use $m$ column vertices with unit
ports and $m-2$ portless row vertices.  All edges run from rows to
columns and all fugacities vanish.  The pair weights are the permanents
of the matrices obtained by deleting the two selected columns.  No
other boundary size is possible.

\begin{lemma}[Adding one column]\label{lem:five-add}
Suppose the restriction to $T$ has a realization of this form.  A new
label $i$ can be added with one new row and one new column whenever
there exist $\lambda_s\ge 0$ such that
\begin{equation}\label{eq:five-extension}
 w_{it}=\sum_{s\in T}\lambda_s w_{st}\qquad(t\in T).
\end{equation}
\end{lemma}
\begin{proof}
Put a unit port at the new column $i$.  The new row has an edge of
weight one to $i$ and an edge of weight $\lambda_s$ to column $s$ for
each $s\in T$.  There are no other new edges.  When port $i$ is
absent, the new row must match column $i$, preserving the old weights.
When the selected ports are $i,t$, expand along the new row.  Choosing
column $s\ne t$ leaves the old permanent with columns $s,t$ removed,
giving \eqref{eq:five-extension} since $w_{tt}=0$.
\end{proof}

\begin{lemma}[A removable label]\label{lem:five-removable}
If $|E|=5$, all off-diagonal entries are positive and
\eqref{eq:five-quartet} holds, some $i\in E$ satisfies
\eqref{eq:five-extension} with $T=E\setminus\{i\}$ and all
$\lambda_s\ge 0$.
\end{lemma}
\begin{proof}
Write $C=\operatorname{adj}W$, a symmetric matrix.  For each $i$ let
$A,B,D$ be the three complementary pair products on $E\setminus\{i\}$.
Expanding the four-by-four principal determinant gives
\begin{align*}
 C_{ii}&=A^2+B^2+D^2-2(AB+AD+BD)\\
       &=-A(B+D-A)-B(A+D-B)-D(A+B-D)<0.
\end{align*}
Indeed the three slacks are nonnegative and sum to $A+B+D>0$.
Thus for each $i$ the unique real solution of
\eqref{eq:five-extension} is
\[
 \lambda^{(i)}_s=\frac{C_{is}}{-C_{ii}}\qquad(s\ne i),
\]
by the off-diagonal entries of $CW=(\det W)I$.  This does not require
$W$ itself to be invertible.

Join $i,s$ if $C_{is}<0$.  This graph has maximum degree one.
Indeed, if $i$ has two neighbors $j,k$, denote the remaining two labels
by $a,b$ and substitute \eqref{eq:five-extension} in $Q(i,j;a,b)$.
The terms indexed by $a,b$ cancel, leaving
\[
 0\le Q(i,j;a,b)
   =2\lambda^{(i)}_j w_{ja}w_{jb}
    +\lambda^{(i)}_k Q(k,j;a,b)<0,
\]
a contradiction.  A matching on five vertices misses a vertex.  For
that $i$ every $\lambda^{(i)}_s$ is nonnegative.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:five-classes}]
For necessity, any circuit signature $f$ satisfies
\[
 f(ij)f(ab)\le f(ia)f(jb)+f(ib)f(ja)
              +f(\varnothing)f(ijab)+f(j)f(iab).
\]
Indeed, in the superposition of the two colored matchings on the left,
switch the path from port $i$.  Its other end is $a,b,j$ or an internal
vertex unmatched in one color.  The switch preserves the product weight,
including the fugacity in the last case, and is reversed by switching
again from $i$.  The displayed inequality is homogeneous and continuous;
on passage to the desired pair-supported signature its last two terms
vanish.  Thus (2) implies (1).

Assume (1).  If active labels $x,y,z$ have $w_{xy}=w_{yz}=0$, a positive
neighbor $u$ of $y$ is distinct from $x,z$, so $w_{xz}w_{yu}=0$ by
\eqref{eq:five-quartet}.  The classes are cliques and interclass weights
are positive.  There are at least two classes.  If $x$ has representative
$r$ in the same class, choose $u$ outside that class with $w_{ru}>0$ and
put $c_x=w_{xu}/w_{ru}$.  Then $w_{xt}=c_xw_{rt}$ for every active $t$
outside the class: when $x\ne r$ and $t\ne u$, two quartet inequalities
force $w_{xt}w_{ru}=w_{xu}w_{rt}$.  Hence we need only realize the
positive quotient on representatives, replacing the port at each
representative by one port for every member $x$ scaled by $c_x$.
Inactive labels get zero-weight ports; no vertices are added.

For two representatives use two isolated columns with port weights
$1,w_{12}$.  For three use a single row, its entry in each column the
weight of the complementary pair.  For four write $q_{rs}$ for the
weight on the pair complementary to $r,s$.  For distinct $r,s>1$ put
$d_{rs}=q_{rs}/(q_{1r}q_{1s})$.  If $\{r,s,t\}=\{2,3,4\}$ put
$h_r=(d_{rs}+d_{rt}-d_{st})/2\ge0$ by \eqref{eq:five-quartet}.
Use column $(0,1)^{\mathsf T}$ at 1 and
$(q_{1r},q_{1r}h_r)^{\mathsf T}$ at $r>1$.  The permanent on columns
$r,s$ is $q_{rs}$ since $h_r+h_s=d_{rs}$ for $r,s>1$.
For five apply Lemma~\ref{lem:five-removable} and then
Lemma~\ref{lem:five-add} to the four remaining representatives.
This gives (3), which implies (2), and the constructions preserve
rationality.

Finally, the $k$ representative ports must have positive weights and
distinct incident vertices since all pairs of representatives are
positive.  Fix a positive-weight matching selecting two of them.  Each
of the other $k-2$ representative vertices must be matched to a distinct
vertex outside the $k$: otherwise an uncovered vertex could take its
port, or an edge between two such vertices could be replaced by both
ports, yielding a positive larger boundary.  Thus $2k-2$ vertices are
necessary.
\end{proof}

%% file: six.tex
\section{A moving port and a convex hull condition}\label{sec:port}

The preceding construction tests whether a label can be added. We now
ask what must remain possible when a port moves through a circuit of
unknown size. Two conditional distributions will keep track of the move:
one changes at each step and the other stays fixed.

Fix $i\in E$ and put $D=E\setminus\{i\}$, with $|D|\ge 2$. In this
section all target pair weights are positive. Rescaling a port multiplies
each coefficient using that port by the same factor. Thus positive
rescalings preserve both realization and approximability, with a final
normalization if needed. Make $w_{ij}=1$ for $j\in D$ by scaling port
$j$ by $1/w_{ij}$. On $D$ this replaces the weights by
\[
 d_{rs}=\frac{w_{rs}}{w_{ir}w_{is}}.
\]
Normalize $d$ to have sum one over unordered pairs and call the result
$d_*$. Quartets through $i$ now give the triangle inequalities on $D$;
the other quartets give Ptolemy's inequalities. This normalization also
appears in \cite[Proposition~7.5]{bhkl}.

Choose any collection $\mathcal H$ of tight triangles of $d_*$, writing
$(r;bc)$ for $d_{bc}=d_{rb}+d_{rc}$ with three distinct indices. Let
$\mathcal D_{\mathcal H}$ consist of the Ptolemaic pseudometrics on $D$
of pair sum one satisfying these equalities. In particular zero distances
are allowed in this compact set. Define
\[
 (M_d v)_{r;bc}=d_{rc}v_b+d_{rb}v_c-d_{bc}v_r,
 \qquad v\in\mathbb R^D,\quad(r;bc)\in\mathcal H.
\]
The constants belong to the kernel. Call $d$ singular for $\mathcal H$
if this kernel also contains a nonconstant vector. This is a rank
condition on $M_d$, not singularity of the distance matrix.

\begin{theorem}\label{thm:hull}
If the pair law is in $\cl$, then for every choice of $i$ and $\mathcal H$,
\[
 d_*\in\operatorname{conv}\{d\in\mathcal D_{\mathcal H}:
                    \dim\ker M_d\ge 2\}.
\]
\end{theorem}

In particular, any linear inequality valid on these singular pseudometrics
must hold at $d_*$. The theorem does not require a common graph topology
or an upper bound on its order.

\subsection{Preparing the approximating circuits}
For a purported
approximating sequence we may first restrict to even boundaries and
renormalize, since the target is even. This restriction has a realization
with zero fugacities \cite[Lemma~1]{two}. Here are the details. For
vertex $v_j$ attach a unit triangle $a_j b_j c_j$ by an edge $v_j a_j$
of weight the old fugacity, joining $c_j$ to $b_{j+1}$ by a unit edge
along the vertex order. Set all fugacities to zero. Once the original
matching is fixed, every formerly uncovered vertex takes its attachment.
The remaining triangle vertices form a path for matching purposes: when
$a_j$ remains, $b_j c_j$ cannot be used since that would strand $a_j$.
The enlarged graph has even order, so the path has even order exactly
for even boundaries. Then the completion is unique.

For such a circuit superpose the two matchings contributing to the left
side of
\begin{equation}\label{eq:switch}
 f(rs)f(tu)\le f(rt)f(su)+f(ru)f(st)+f(\varnothing)f(rstu).
\end{equation}
Interchange colors on the path starting at $r$. Its other end is one of
$s,t,u$; the same switch recovers the input, preserving product weight.

\subsection{A random reduction of graph order}
Write
\[
 X_T=\frac{f(T)}{\sum_{S\subseteq D} f(S)},\qquad
 Y_T=\frac{f(T\cup\{i\})}{\sum_{S\subseteq D} f(S\cup\{i\})}
 \quad (T\subseteq D).
\]
Both masses are positive eventually. The target slices $X_*,Y_*$ are
supported on pairs and singletons respectively; $Y_*$ is uniform on $D$.
In particular $X_*$ has pair entries $d_*$.
Use subscripts for coordinates, for example $X_{ab}=X_{\{a,b\}}$.
Every product in \eqref{eq:switch} uses the same number of factors from
each slice, so the inequality holds for the separately normalized slices.

\begin{lemma}\label{lem:move}
Starting at $(X,Y)$ there is a finite random process in the product of
two probability simplices satisfying \eqref{eq:switch} at each state.
At a step only one slice can change, and its conditional mean is its old
value. At termination one slice gives mass zero to every subset containing
some fixed label $j\in D$ (depending on the outcome).
\end{lemma}
\begin{proof}
Track a zero-fugacity graph with port $i$ in either orientation. Its
physical unused and used slices, separately normalized, mean $(X,Y)$ in
forward orientation and $(Y,X)$ in reverse. Reversal is realized by
replacing the port by an edge of its weight to a fresh vertex with unit
port $i$: this exchanges the two physical slices. The auxiliary vertex
justifies \eqref{eq:switch} but is not part of the graph being reduced.

If another port $j$ shares the vertex $v$ of $i$, the physical used
slice already has the asserted zeros. Otherwise let $g$ denote the
signature after deleting $v$, and $g_e$ the signature after deleting
both $v,u$ for an edge $e=vu$, setting coefficients requiring deleted
ports to zero. Before normalization the used slice is $p_i g$ and the
unused slice is $\sum_e p_e g_e$, where $p$ denotes the weights. Choose
$e$ proportionally to $p_e\|g_e\|_1$, ignoring zero terms. Delete $v$,
put a unit port $i$ at $u$ and reverse orientation. The new physical
unused and used slices are $g,g_e$ before normalization. Both have
positive mass. This fixes the old physical used distribution in its
interpreted slot and replaces the other by a sample with the right
mean. Each step removes a vertex, so a collision is compulsory.
\end{proof}

Both slices and every bilinear function of them are therefore bounded
martingales. We may stop early and keep all values constant up to the
initial graph order. This order need not be bounded along the sequence.

\subsection{Stopping at a loss of rank}
For $(r;bc)\in\mathcal H$ set
\[
 L_{r;bc}(X,Y)=Y_b X_{rc}+Y_c X_{rb}+X_\varnothing Y_{rbc}-Y_r X_{bc}.
\]
These slacks are nonnegative by \eqref{eq:switch} and vanish at
$(X_*,Y_*)$. Write $L$ for their vector and $v_{\rm off}$ for all
coordinates of a vector on $2^D$ except singletons. Define
\[
 s(X)=\min_{\sum v_T=0,\ \|v\|_2=1}
 \big(\|L(X,v)\|_2^2+\|v_{\rm off}\|_2^2\big)^{1/2}.
\]
This function is continuous by compactness of the constraint set.
For a pair-supported $X$ with entries $d\in\mathcal D_{\mathcal H}$,
the condition $s(X)=0$ says precisely that $d$ is singular for
$\mathcal H$: subtract the mean from any nonconstant kernel vector
and normalize it on the singleton coordinates.

\begin{proof}[Proof of Theorem~\ref{thm:hull}]
Index the approximating circuits by $n$. Put
$Z=(L(X,Y),Y_{\rm off})$. Its coordinates are nonnegative, uniformly
bounded martingales. Set $\eta_n=\|Z_0\|_1+1/n\to0$, using subscript
zero for the initial state. Stop at a collision or the first state with
$s(X)\le\eta_n^{1/4}$, whichever comes first, and denote stopped values
by a subscript $\tau$. If $Y$ changes then $X$ is fixed at a point
above the stopping threshold. Since $\Delta Y$ has mass zero,
\[
 \|\Delta Y\|_2^2\le \eta_n^{-1/2}\|\Delta Z\|_2^2.
\]
This is automatic if $Y$ does not change. Distinct increments of a
finite martingale are orthogonal in expectation by conditioning on the
past. Summing and using $0\le Z_j\le 3$ coordinatewise gives
\[
 \E\|Y_\tau-Y_0\|_2^2\le \eta_n^{-1/2}\E\|Z_\tau-Z_0\|_2^2
 \le 3\eta_n^{1/2}.
\]
In particular $Y_\tau$ tends in probability to $Y_*$. The sum of the
slacks and the mass of $X_\tau$ off pairs tend to zero in mean by
nonnegativity and preservation of their initial means.

Take a weakly convergent subsequence of the stopped laws on the compact
product of simplices. All the preceding mean and second-moment relations
pass to the limit by continuity. Almost surely $Y=Y_*$, $X$ is supported
on pairs and $L=0$. The inequalities \eqref{eq:switch} persist, so the
pair entries $d$ of $X$ belong to $\mathcal D_{\mathcal H}$: a quartet
through $i$ is a triangle inequality, and $L=0$ gives its specified
equalities. Since $X$ was a martingale, $\E d=d_*$.

A terminal collision is a closed condition, a finite union of coordinate
zero sets. The limit is supported on the union of the collision set and $\{s(X)=0\}$: for each
$\epsilon>0$ the stopped states eventually belong to the closed union
of the collision set and $\{s\le\epsilon\}$. A collision cannot occur
in the limit. The uniform singleton law uses every label, and if some
$j$ were missing in $X$ then $d_{jk}=0$ for all $k$. The triangle
inequalities would force $d=0$, contrary to its mass. Thus $s(X)=0$
almost surely. The singular set is compact and its convex hull in finite
dimension is compact, so the barycenter $d_*$ belongs to that hull.
\end{proof}

\section{Six labels and complete splits}\label{sec:split}

\begin{theorem}\label{thm:six}
On $E=\{i,a,a'\}\sqcup B$, $|B|=3$, put $w_{bc}=2$ for distinct
$b,c\in B$ and $w_{rs}=1$ on all other pairs. The law $w/18$ satisfies
all quartet inequalities but lies outside $\cl$.
\end{theorem}

The complementary products are $(1,1,1)$, $(2,1,1)$ or $(2,2,2)$
according as the quartet meets $B$ in one, two or three elements. We
first prove a statement using only six of the nine tight quartets.
Write $A=\{a,a'\}$, $D=A\cup B$.

\begin{proposition}\label{prop:sixzeros}
No strictly positive array on the pairs of $E$ with
\begin{equation}\label{eq:tight}
 w_{ir}w_{bc}=w_{ib}w_{rc}+w_{ic}w_{rb}
 \qquad (r\in A,\ \{b,c\}\subset B,\ b\ne c)
\end{equation}
can be approximated by nonnegative matchings circuits after normalization.
\end{proposition}

\begin{proof}
Apply Theorem~\ref{thm:hull} with the six triangles $(r;bc)$ from
\eqref{eq:tight}. For every $d\in\mathcal D_{\mathcal H}$ one has
$d_{bc}=d_{ab}+d_{ac}=d_{a'b}+d_{a'c}$. The three differences
$d_{ab}-d_{a'b}$ have all pair sums zero, hence each vanishes. Set
$x_b=d_{ab}=d_{a'b}$ and $y=d_{aa'}$. If $y>0$, all $x_b$ are positive
since $y\le 2x_b$. Now $M_d v=0$ implies
\[
 \frac{v_b-v_r}{x_b}+\frac{v_c-v_r}{x_c}=0
 \qquad(r\in A,\ b\ne c\in B).
\]
Again all three pair sums vanish, for each $r$, so $v$ is constant.
Every singular $d$ therefore satisfies $d_{aa'}=0$, as does every convex
combination of such $d$. This contradicts positivity of $(d_*)_{aa'}$.
\end{proof}

Theorem~\ref{thm:six} follows since its array satisfies \eqref{eq:tight}.
Lowering $w_{aa'}$ from one to any positive value at most one preserves
both the obstruction and all quartet inequalities.

%% file: splits.tex
\subsection{Four equalities force a fifth}
Four specified equalities already give a complete test on a family of
six-label arrays. For necessity we use the convex hull condition. For
sufficiency we add two labels to a four-label realization. Write $ij\mid kl$ for the equality
 $w_{ij}w_{kl}=w_{ik}w_{jl}+w_{il}w_{jk}$.

\begin{theorem}\label{cor:marks}
Suppose a positive array on six labels satisfies the quartet inequalities
and the four equalities
\[
 01\mid23,\quad 01\mid24,\quad 05\mid23,\quad 05\mid34.
\]
Its law is approximable if and only if $01\mid25$ also holds. In that
case it is exactly realizable on ten vertices, the minimum possible.
\end{theorem}
\begin{proof}
First assume approximability.
Take anchor $0$ and the four indicated triangles in Theorem~\ref{thm:hull}.
For $d\in\mathcal D_{\mathcal H}$ write
\[
 (x,y,z,t,p,q,r)=(d_{12},d_{13},d_{14},d_{15},d_{25},d_{35},d_{45}).
\]
Thus $d_{23}=x+y=p+q$, $d_{24}=x+z$, $d_{34}=q+r$. By the triangle
inequalities the slack in the conclusion satisfies
\[
 0\le g=x+t-p=t-y+q\le\min\{2x,2q,z+q+r-y\}.
\]
If $g>0$, subtract $v_1$ from all entries of any $v\in\ker M_d$ and
write $s=v_2$ for the resulting second entry. The first three rows give
$v_3=-ys/x$, $v_4=-zs/x$ and $v_5=(q-y)s/x$, using $x+y=p+q>0$.
The fourth gives
\[
 0=rv_3+qv_4-(q+r)v_5=-q(z+q+r-y)s/x.
\]
Hence $s=0$ and the original vector was constant. Thus $g$ vanishes on
the singular set and, by linearity, at $d_*$, as required.

Conversely, normalize $w_{0j}=1$ and use $d$ for the remaining weights
without the pair-sum normalization. The fifth equality gives $p=x+t$
and hence $y=t+q$. Realize the four labels $0,1,4,5$ by the two-row
construction of Section~\ref{sec:five}. Add label 2 by taking row 1 of
the pair array plus $x$ times row 0 in Lemma~\ref{lem:five-add}. The
entries in columns $0,1,4,5$ are $1,x,x+z,x+t$. Then add label 3 by
row 5 plus $q$ times row 0. The entries in columns $0,1,2,4,5$ are
$1,t+q,p+q,r+q,q$. This gives precisely the required array. Undo the
port scaling. The unused-port lower bound gives $2\cdot6-2=10$.
\end{proof}

The forward implication holds on any six labels in a larger positive
array in the closure: set the other port weights to zero and renormalize.
The retained mass is positive, so this operation is continuous at the target.

\subsection{The entire complete split family}
For positive integers $a,b$, let $CS(a,b)$ have disjoint parts $P,B$
of sizes $a,b$. Give distinct points of $B$ distance two, and all
other distinct points distance one. This is the shortest-path metric
of a clique joined to an independent set. It always passes the quartet
tests: a two-two split gives products $(2,1,1)$, and otherwise the
three products agree.

The positive construction extends to two arbitrary constant blocks.
For $a\le b$ give pairs within the smaller part weight $\alpha$, pairs
within the larger part weight $\beta$, and cross pairs weight $\gamma$,
all positive. Put $\rho=\alpha\beta/\gamma^2$. If $a\ge2$, the quartet
test is exactly $\rho\le2$.

\begin{proposition}\label{prop:blocks}
The two-block array has an exact bipartite realization of minimum order
$2(a+b)-2$ if $a=1$ or if $a\ge2$ and $\rho\le a/(a-1)$.
Rational weights give a rational realization.
\end{proposition}
\begin{proof}
A constant pair array on $n\ge3$ labels is realized by an all-ones
$(n-2)\times n$ matrix, scaling a single row by the desired weight
divided by $(n-2)!$. For $a=1$ start with the constant $\beta$ array
and scale the single exceptional port by $\gamma/\beta$; use the
two-port base case if $a+b=2$.

For $a\ge2$ start with the smaller part and one label of the larger
part, using the constant $\alpha$ array and scaling this last port by
$\gamma/\alpha$. To maintain unit ports in Lemma~\ref{lem:five-add},
absorb any port weights $p_j>0$ by dividing column $j$ by $p_j$ and
multiplying one row by $\prod_j p_j$. Each complementary permanent then
acquires exactly the two deleted port weights.

When $m\ge1$ larger-part labels are present, put
\[
 u=a-(a-1)\rho,\qquad D_m=(a-1)\rho+mu,\qquad
 \lambda_P=\frac{\beta}{\gamma D_m},\quad
 \lambda_B=\frac{u}{D_m}.
\]
Use these nonnegative coefficients on each old label in the smaller
and larger parts respectively. Indeed
\[
 (a-1)\alpha\lambda_P+m\gamma\lambda_B=\gamma,\qquad
 a\gamma\lambda_P+(m-1)\beta\lambda_B=\beta.
\]
The extension lemma adds two vertices each time. The unused-port
argument of Theorem~\ref{thm:five-classes} applies to every order.
\end{proof}

\begin{theorem}\label{thm:splits}
The pair law of $CS(a,b)$ is approximable if and only if $\min(a,b)\le2$.
In every affirmative case the minimum exact order is $2(a+b)-2$.
\end{theorem}
\begin{proof}
If both parts have size at least three, restriction to three labels in
each contradicts Theorem~\ref{thm:six}. Otherwise order the parts by
size. For smaller size two the ratio is $\rho=2$ in either order;
Proposition~\ref{prop:blocks} applies, as it does for size one.
\end{proof}

%% file: transfer.tex
\subsection{An alternative by inverse transfer}

This proof avoids cofactors. We successively decrease entries in one
row and its matching column until either two labels merge or the array
reduces to a line metric. Reversing a step costs two vertices.  Suppose all ten pair
weights on five labels are positive.  A four-set is tight if one of
its quartet inequalities is an equality.  Its winning pairing, the
partition into two pairs whose product equals the sum of the other
two products, is unique by positivity.

Suppose two tight sets have winning pairings with no edge in common.
Each pairing has exactly one edge in the common triple and these two
edges must be different.  Naming their common vertex $a$, we can write
the two winners as $ab\mid cd$ and $ac\mid be$.  By positive diagonal
scaling normalize $w_{ax}=1$ for every $x\ne a$.  Such scaling preserves
all quartet inequalities, equalities and winners, and is reversed by
scaling the port weights.  Write $d_{xy}=w_{xy}$ away from $a$; these
numbers satisfy the triangle inequalities by the quartets containing
$a$.  Put $u=d_{db}$, $v=d_{bc}$, $z=d_{ce}$.  The two equalities give
$d_{dc}=u+v$ and $d_{be}=v+z$.  The quartet on $b,c,d,e$ yields
\[
 (u+v)(v+z)\le v d_{de}+uz,\qquad d_{de}\ge u+v+z.
\]
The triangle inequalities give the reverse bound.  Hence $d$ is the
line metric on $d,b,c,e$ with consecutive gaps $u,v,z$.  Every quartet
is tight.  The three additional winners are $ab\mid de$, $ac\mid de$
and $be\mid cd$; every winning edge occurs exactly twice.

To realize this line metric use five columns with unit ports and three
rows, with zero fugacities throughout.  Row $s$ has unit edges to line
columns $s,s+1$ and an edge to column $a$ weighted by the $s$th gap.
Deleting $a$ and one line column gives a unique matching of weight one.
Deleting line columns $p<q$ lets column $a$ match row $s$ precisely for
$p\le s<q$: the remaining incidence graph is the union of the two
paths on either side of this row, each requiring one deleted column.
Each side then has a unique matching.  The sum of weights is the
required line distance.

Otherwise any two winning pairings have an edge in common.  If there
is at least one, they all share an edge $ab$.  Indeed, once two are
$ab\mid cd$ and $ab\mid ce$, a third not using $ab$ would have to
contain both $cd$ and $ce$, which is impossible.  Thus there are at
most three tight sets.  Take $j=a$ and any $i\notin\{a,b\}$.  With no
tight sets take any distinct $i,j$.  In either case every tight set
contains $j$ and no winner contains the edge $ij$.

Decrease $w_{ix}$ to $w_{ix}-t w_{jx}$ for $x\notin\{i,j\}$, also
changing the symmetric entries, leaving all other entries fixed.
Quartet slacks not involving $i$ are unchanged.  A slack involving
$i$ but not $j$ decreases by $t$ times the original slack obtained by
substituting $j$ for $i$.  On $i,j,x,y$, only $Q(i,j;x,y)$ changes,
decreasing by $2t w_{jx}w_{jy}$.  Thus all old tight inequalities
stay tight, and every decreasing inequality starts strictly positive.
Advance to the first new equality among the finitely many quartet
and entrywise inequalities.  Its time is positive and finite since
$t\le\min_{x\notin\{i,j\}}w_{ix}/w_{jx}$.  Either an entry vanishes,
reducing to at most four active classes, or the number of tight sets
strictly increases.

The inverse operation on a circuit costs two vertices.  If ports $i,j$
are at vertices $v_i,v_j$ with weights $p_i,p_j$, remove port $i$,
add two zero-fugacity vertices $r,c$ and a unit port $i$ at $c$, and
add edges $rc,rv_i,rv_j$ of weights $1,p_i,tp_j$, respectively.  Keep
port $j$.  The old $ij$ weight was unchanged and positive, so these
two old vertices are distinct.  Without port $i$, edge $rc$ is forced.
With port $i$, the first old choice $rv_i$ restores the old contribution
and $rv_j$ supplies $t$ times the old contribution with $i$ replaced by
$j$, or zero if $j$ is already selected.  In particular no off-pair
boundary is introduced.

The branch ending at a zero takes at most four transfers, since every
intermediate positive non-line array has at most three tight sets.
The branch ending at a line takes at most three transfers: three old
winners sharing one edge cannot persist on a line, where each winning
edge occurs only twice.  Thus this alternative argument gives order
at most $\max\{6+2\cdot4,8+2\cdot3\}=14$, rather than the optimal eight.

%% file: quant.tex
\section{An explicit total variation gap}\label{sec:quant}

Theorem~\ref{thm:six} rules out convergence without giving a numerical
radius. For the symmetric six-label example we bound the error by stopping
at a fixed distance from the two target slices. The bound below is not
claimed to be sharp.

\begin{theorem}\label{thm:quant}
Let $E=\{i\}\sqcup A\sqcup B$, $A=\{a,a'\}$, $|B|=3$, and let
$w$ have weight two on pairs in $B$, one on all other pairs, and zero
elsewhere. Every $p\in\cl$ satisfies
\[
 d_{\rm TV}(p,w/18)=\tfrac12\|p-w/18\|_1
 \ge \frac{1}{991745440}>10^{-9}.
\]
\end{theorem}
\begin{proof}
By continuity it suffices to treat normalized circuit laws within
$10^{-5}$ of the target. Conditioning on even boundaries cannot increase
this distance: it only increases the overlap
$\sum_S\min\{p(S),w(S)/18\}$. Use the zero-fugacity realization of the
conditioned law as in Section~\ref{sec:port}, cf.\ \cite[Lemma~1]{two}.
Write $p$ for this law and $\tau=d_{\rm TV}(p,w/18)$. All decimals
below are exact.

Apply Lemma~\ref{lem:move}, scaling the slices without and with $i$ to
masses $13$ and $5$, respectively. Write $X,Y$ for the scaled slices
and $X_*,Y_*$ for their targets, the corresponding slices of $w$.
Both initial slices have positive mass since $\|18p-w\|_1=36\tau$.
Use $\alpha\in A$ and unordered pairs $bc\subset B$ to index the six slacks
\[
 L_{\alpha;bc}=Y_bX_{\alpha c}+Y_cX_{\alpha b}+X_\varnothing Y_{\alpha bc}-Y_\alpha X_{bc}.
\]
Set $T=\sum L_{\alpha;bc}$, $U=\sum_{|S|\ne2}X_S$,
$V=\sum_{|S|\ne1}Y_S$ and $Y_{\rm off}=(Y_S)_{|S|\ne1}$.
These are nonnegative martingales by \eqref{eq:switch} and the
one-slice updates. Stop when either slice first has Euclidean distance
at least $1/2$ from its target, then freeze the process until the
initial graph order. A collision gives distance at least one in the
affected slice, so the threshold is always reached.

\smallskip\noindent\emph{Initial errors.}
Rescaling either slice of $18p$ costs exactly its mass error in
$\ell^1$, at most the other slice's $\ell^1$ error. Thus
\[
 \|X_0-X_*\|_1,\ \|Y_0-Y_*\|_1\le36\tau,\qquad U_0,V_0\le18\tau,
\]
since the rescaled differences have mass zero. At $w$, $T=0$ and its
gradient is $2,-2$ on cross and $B$ pairs of $X$, $-6,4$ on $A,B$
singletons of $Y$, and zero elsewhere. The positive and negative parts
of $18p-w$ each have mass $18\tau$. The linear term is therefore at
most $180\tau$; each slack contributes at most $(36\tau)^2$ to the
bilinear remainder. Each raw slice mass differs from its target by at
most $18\tau$, so after rescaling
\[
 T_0\le\frac{180\tau+6(36\tau)^2}{(1-18\tau/5)^2}\le200\tau.
\]
At every step, including the last, the unchanged slice is within $1/2$
of its target. The three positive terms of a slack use distinct entries
of each slice, giving $L_{\alpha;bc}\le\max\{2.5\cdot5,1.5\cdot13\}<20$.

\smallskip\noindent\emph{Second moment.}
Let $M_X$ be the singleton columns of the map $v\mapsto L(X,v)$.
At the target its rows act by $v_b+v_c-2v_\alpha$. The squared singular
values are $20,12,2,2,0$: the corresponding spaces are spanned by the
vector $(3,3,-2,-2,-2)$ ($A$ first), the contrast on $A$, the two
contrasts on $B$, and the constant vector, respectively. Each pair
entry occurs at most twice, so
$\|M_X-M_{X_*}\|_F\le\sqrt2\|X-X_*\|_2$.

On a $Y$-update let $v$ be the singleton part of $\Delta Y$,
$s=\Delta V$, and $v_0=v+s\mathbf1/5$, of sum zero. The fixed slice
$X$ is within $1/2$ of $X_*$ and the six triples are distinct. Thus
\begin{align*}
 \sqrt2\|v_0\|_2&\le\|M_{X_*}v\|_2\\
 &\le\|\Delta L\|_2+\tfrac12\|\Delta Y_{\rm off}\|_2
      +(\|v_0\|_2+|s|/\sqrt5)/\sqrt2.
\end{align*}
Isolate $\|v_0\|_2$ and use $(u+v+w)^2\le1.25u^2+10v^2+10w^2$.
Since $\|v\|_2^2=\|v_0\|_2^2+s^2/5$, this gives, also on $X$-updates,
\[
 \|\Delta Y\|_2^2\le 2.5\|\Delta L\|_2^2
       +6\|\Delta Y_{\rm off}\|_2^2+2.2(\Delta V)^2.
\]
Use unsubscripted variables for stopped values and set
$\delta=\|Y-Y_*\|_2$. Sum in expectation using orthogonality of
martingale increments, $\|L\|_2^2\le20T$ and
$\|Y_{\rm off}\|_2^2\le V^2\le5V$. We obtain
\begin{equation}\label{eq:quant-second}
 \E\delta^2\le(36\tau)^2+2.5\cdot20 T_0+8.2\cdot5 V_0\le11000\tau.
\end{equation}

\smallskip\noindent\emph{A deterministic bound at the stop.}
Write $y=X_{aa'}$, $X_{ab}=x_b+z_b$, $X_{a'b}=x_b-z_b$,
$d_{bc}=X_{bc}$. Put
\[
 r_{bc}=x_b+x_c-d_{bc},\qquad s_{bc}=z_b+z_c,\qquad
 h_{bc}=x_b+x_c-\tfrac12d_{bc}-y.
\]
Summing over the three pairs in $B$ and using the mass constraint gives
\begin{equation}\label{eq:quant-mass}
 H:=\sum_{bc}h_{bc}=2\sum_b x_b-\tfrac12\sum_{bc} d_{bc}-3y,
 \qquad 13y=13-U+3\sum_{bc}r_{bc}-4H.
\end{equation}
Writing $q=T+U$, we claim
\begin{equation}\label{eq:quant-stop}
 H+4500\delta^2+400q\ge .05.
\end{equation}
Otherwise $H\ge-39$ gives $\delta<.094$, $q<.1$ and
$\eta:=\delta+q/26<.1$. Replacing $Y$ by $Y_*$ changes the slacks to
$r_{bc}\pm s_{bc}$. Their total absolute change is at most
$(26+4U)\delta$: each pair entry of $X$ occurs at most twice and
$X_\varnothing$ six times. Consequently
\[
 \|r\|_1,\ \|s\|_1\le [T+(26+4U)\delta]/2\le14\eta,
 \qquad |z_b|\le7\eta,
\]
using $2z_b=s_{bc}+s_{be}-s_{ce}$ for $B=\{b,c,e\}$.
By \eqref{eq:quant-mass}, $y>1-(.1+3\cdot1.4+.2)/13>.65$.
The inequality $Y_b y\le Y_a X_{a'b}+Y_{a'}X_{ab}+X_\varnothing Y_{aa'b}$
gives $2x_b\ge(.9\cdot.65-.01)/1.1>.52$. Averaging the two slack
formulas at $bc$ now gives $1.1d_{bc}\ge .9(x_b+x_c)-T/2$, so
$d_{bc}>.35$.

By \eqref{eq:switch}, $yd_{bc}\le2x_bx_c-2z_bz_c+X_\varnothing X_{aa'bc}$.
Equivalently,
\[
 d_{bc}h_{bc}\ge\tfrac12[(x_b-x_c)^2-r_{bc}^2]
                       +2z_bz_c-X_\varnothing X_{aa'bc}.
\]
Since $X_\varnothing\sum_{bc}X_{aa'bc}\le U^2$, the negative parts
$h_{bc}^-=\max(0,-h_{bc})$ satisfy
\[
 \sum_{bc} h_{bc}^-\le
 \frac{(14\eta)^2/2+6(7\eta)^2+U^2}{.35}\le1120\eta^2+3U^2.
\]
Since $\eta^2\le(9/8)\delta^2+9(q/26)^2$ and $q<.1$,
$4500\delta^2+400q\ge4000\eta^2+390q$. Failure of
\eqref{eq:quant-stop} therefore implies
\[
 2880\eta^2+389q<.05,\qquad
 \|h\|_1=H+2\sum_{bc}h_{bc}^-<.05,
\]
using $6U^2\le q$. Hence $\eta<.0042$, $q<.001$, $\|r\|_1<.06$
and $|z_b|<.03$. Equation~\eqref{eq:quant-mass} gives $|y-1|<.03$.
Inverting the three pair sums $x_b+x_c-2y=2h_{bc}-r_{bc}$ gives
$|x_b-y|\le\|h\|_1+\|r\|_1/2<.08$. Since $d_{bc}=2(y+h_{bc}-r_{bc})$,
\[
 \|d-2\mathbf1\|_2\le2(\sqrt3\cdot.03+.05+.06)<.324.
\]
Combining the two cross entries for each $b$ gives
\[
 \|X-X_*\|_2^2<.03^2+6(.11^2+.03^2)+.324^2+.001^2<1/4.
\]
Together with $\delta<.1$ this contradicts stopping, proving
\eqref{eq:quant-stop}.

Finally $H$ is linear in $X$, with coefficients in $[-3,1]$ and target
value zero. Thus $\E H=H_0\le72\tau$. Taking expectations in
\eqref{eq:quant-stop} and applying \eqref{eq:quant-second} yields
\[
 .05\le [72+4500\cdot11000+400(200+18)]\tau=49587272\tau,
\]
as required.
\end{proof}

\begin{corollary}\label{cor:quant-strict}
Change the common weight two to $t=2-10^{-9}$ and normalize to a law
$\mu_t$. Every quartet inequality is strict and every singleton Rayleigh
matrix is positive definite and completely positive. For every $p\in\cl$,
\[
 d_{\rm TV}(p,\mu_t)\ge\frac1{991745440}-\frac2{17999999997}>0.
\]
\end{corollary}
\begin{proof}
Up to permutation, the raw product triples are $(1,1,1)$, $(t,1,1)$
and $(t,t,t)$. For the raw Rayleigh matrices, if both anchors lie in $B$,
divide the row and the column of the remaining $B$ label by $t$:
its diagonal entry $t^2$ becomes one and its off-diagonal entries
$t/2$ become $1/2$. Leave all other anchor types unchanged. Each
resulting matrix is affine in $t$, hence a convex combination of
$(I+\mathbf1\mathbf1^{\mathsf T})/2$ at $t=1$ and the correspondingly
scaled matrix from Proposition~\ref{prop:cp} at $t=2$. Both are positive
definite and completely positive. Convex combinations and positive
diagonal congruences preserve both properties, as does normalization.
Only the twelve weights outside the $B$ pairs gain probability, so
\[
 d_{\rm TV}(\mu_t,w/18)=12\left(\frac1{12+3t}-\frac1{18}\right)
 =\frac2{17999999997}.
\]
Apply Theorem~\ref{thm:quant} and the triangle inequality.
\end{proof}